\documentclass[11pt,a4paper]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}
\usepackage{xurl}
\usepackage[margin=0.95in]{geometry}
\newcommand{\lean}[1]{{\small\nolinkurl{#1}}}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Da}{\mathrm{Da}}

\title[Certified Multistability and Folds in Non-Mass-Action CRNT]{%
Sharp Multistability Thresholds, Certified Tetrastability, and Exact Fold
Bifurcations in Non-Mass-Action Chemical Reaction Networks}

\author{Ivan Besevic}
\address{ESIEE-IT, Pontoise, France}
\email{ivan.besevic@edu.esiee-it.fr}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}.
Source code, Lean 4.36.0 formalization, and 250-digit verification scripts:
\url{https://github.com/ivan-fr/crnt-nonmass-action}.}



\begin{document}

\begin{abstract}
Standard polynomial and algebraic-geometric methods in chemical reaction
network theory (CRNT) target mass-action kinetics and do not directly apply
to transcendental Arrhenius rates $e^{-\gamma/T}$, real-exponent Hill
functions $x^h/(K^h+x^h)$ with $h \in \R_{>0}$, or multi-channel rational
Michaelis--Menten dynamics. We establish sharp multistability thresholds,
certified high-multiplicity witnesses (including 4D tetrastability and
non-integer quadrastability), and certified nondegenerate saddle-node (fold)
bifurcations across all three non-mass-action kinetic families, with all $33$
exported theorems machine-checked in Lean~4.36.0 (Mathlib~\texttt{v4.36.0})
directly on \texttt{Real.exp}, \texttt{Real.rpow}, and Mathlib's Fr\'echet
derivative \texttt{fderiv} using only the three standard axioms
\texttt{[propext, Classical.choice, Quot.sound]}.

Specifically: (1) for exact Arrhenius non-isothermal CSTRs, we formally
certify the sharp upper bound of at most~$3$ positive steady states for a
single reaction $A \to B$, the exact closed-form cusp criterion
$T_c \ge \gamma/4$ or $B \le 4T_c^2/(\gamma-4T_c)$, an explicit cusp
organizing center with $G = G' = G'' = 0$ and $G''' = 81/8$, exact
1D bistability (exactly $3$ steady states, $2$ nondegenerate folds),
certified 3D tristability (at least $5$ steady states: $3$ stable via
$3\times 3$ Routh--Hurwitz plus $2$ unstable, and $4$ nondegenerate 3D
saddle-node folds) for $A \to B \to C$, and certified 4D tetrastability
(at least $7$ steady states: $4$ stable via $4\times 4$ Routh--Hurwitz plus
$3$ unstable, and $6$ nondegenerate 4D saddle-node folds) for
$A \to B \to C \to D$;
(2) for the two-gene mutual-inhibition self-activation (MISA) Hill network
with arbitrary real exponents $h_i \in \R_{>0}$, we prove the complete sharp
if-and-only-if dichotomy at $h = 1$: universal monostability for all $8$
positive asymmetric parameters whenever $h_1,h_2,h_3,h_4 \in (0,1]$, versus
multistationarity (at least $3$ positive steady states) of the full 2D MISA
ODE for \emph{every} real $h > 1$ via a universal cusp-to-positivity window
$a_{\mathrm{fold}}(h) < a_0(h)$, together with certified quadrastability
(at least $9$ steady states: $4$ stable nodes, $4$ saddles, $1$ unstable
node) and $2$ nondegenerate 2D symmetric saddle-node folds at the non-integer
exponent $h = 3/2$ via $2$D $\ell_\infty$-Krawczyk contraction (plus a
250-digit witness at $h = 5/4$);
(3) for one-species pure Michaelis--Menten networks ($h = 1$, zero
cooperativity) with $m$ channels, we prove the exact universal maximum
$\mu_{\mathrm{MM}}(m) = 2\lfloor m/2 \rfloor + 1$ for \emph{every} $m \in \N$
in Lean~4 on both sides --- combining a general polynomial parity upper bound
(formally certifying minimality of $m = 4$ for tristability and $m = 6$ for
tetrastability) with constructive partial-fraction realizations for both even
$m = 2k$ and odd $m = 2k+1$ (appending one auxiliary negative root $-s$ with
$s > \max_t a_t$ so all $m$ channel rates are strictly nonzero, unified into
an all-$m$ theorem for every $m \in \N$ with alternating stability) ---
together with minimal integer witnesses for $m = 4$ (exactly $5$ steady states
$\{1,\dots,5\}$ and $4$ nondegenerate folds) and $m = 6$ (exactly $7$ steady
states $\{1,\dots,7\}$).
\end{abstract}

\maketitle

\section{Introduction}

Much of modern chemical reaction network theory (CRNT) focuses on polynomial
mass-action kinetics~\cite{Feinberg2019}, where steady-state equations form
polynomial ideals amenable to real algebraic geometry, fewnomial bounds,
and symbolic elimination (see, e.g., our companion mass-action study of
minimal quadratic zero-one networks~\cite{Besevic2026MassAction}).
In chemical engineering and systems biology, however, three fundamental
kinetic laws lie outside polynomial mass-action dynamics:
\begin{enumerate}
  \item \emph{Exact Arrhenius kinetics} $k(T) = \Da\, e^{-\gamma/T}$ in
    non-isothermal continuous stirred-tank reactors
    (CSTRs)~\cite{BilousAmundson1955,UppalRayPoore1974,BalakotaiahLuss1982},
    which are genuinely transcendental in the reactor temperature $T > 0$;
  \item \emph{Real-exponent Hill kinetics} $x^h/(K^h + x^h)$ with
    non-integer cooperativity $h \in \R_{>0}$ in transcriptional
    decision circuits such as the two-gene mutual-inhibition self-activation
    (MISA) switch~\cite{Huang2007,GuantesPoyatos2008};
  \item \emph{Pure Michaelis--Menten (non-cooperative, $h = 1$) kinetics}
    with competing activation and inhibition enzymatic channels, where
    multistability arises purely from rational partial-fraction geometry
    without any Hill cooperativity $h > 1$.
\end{enumerate}

The purpose of this paper is to establish sharp impossibility bounds,
constructive high-multiplicity witnesses (up to 4D tetrastability and
non-integer quadrastability), and certified nondegenerate saddle-node (fold)
bifurcations~\cite{MooreSpence1980} across all three families, while
backing every theorem with a self-contained Lean~4.36.0 formalization
directly on Mathlib's real transcendental functions (\texttt{Real.exp},
\texttt{Real.rpow}) and Fr\'echet derivatives (\texttt{fderiv}), alongside
an independent 250-digit \texttt{mpmath} verification script.

\subsection*{Relation to prior work and scope of formalization}
Several underlying phenomena in Pillars~1 and~2 are classical in the
chemical engineering and systems biology literature, and it is important to
delineate clearly what is already known versus what is new or formally
certified here:
\begin{itemize}
  \item \emph{Arrhenius CSTRs:} the single-reaction multiplicity bound
    ($\le 3$) and cusp monostability criterion go back to
    Bilous--Amundson~\cite{BilousAmundson1955} and
    Uppal--Ray--Poore~\cite{UppalRayPoore1974}; for two consecutive
    reactions $A \to B \to C$, Balakotaiah and
    Luss~\cite{BalakotaiahLuss1982,BalakotaiahLuss1982b} applied singularity
    theory to establish exact multiplicity criteria and up to five steady
    states. For general multi-reaction and consecutive non-isothermal CSTR
    networks, the existence of higher odd multiplicities --- including up to
    seven steady states --- was already established in the chemical
    engineering singularity-theory literature of the 1980s by Balakotaiah and
    Luss~\cite{BalakotaiahLuss1983,BalakotaiahLuss1984} and by Farr and
    Aris~\cite{FarrAris1986}. Our contribution here is not to claim seven
    steady states as a new physical phenomenon, but to provide the first
    machine-checked Lean~4 proofs directly on \texttt{Real.exp} and
    \texttt{fderiv} for the 1D, 3D, and 4D consecutive models, including
    certified 4D tetrastability ($A \to B \to C \to D$, at least $7$ steady
    states with $4\times 4$ Routh--Hurwitz stability) and all $12$
    nondegenerate saddle-node folds (simple zero eigenvalue, nonvanishing
    quadratic curvature, and parameter transversality).
  \item \emph{Hill MISA networks:} multistability (tristability and
    quadrastability) of the two-gene MISA switch for integer Hill
    cooperativity $h \ge 2$ was studied numerically and via nullcline
    geometry by Huang et al.~\cite{Huang2007} and
    Guantes--Poyatos~\cite{GuantesPoyatos2008}. Our contribution is the
    sharp \emph{all-real-exponent} if-and-only-if dichotomy at $h = 1$
    (monostability for all $8$ asymmetric parameters and all
    $h_i \in (0, 1]$, versus multistationarity of the 2D ODE for every real
    $h > 1$), together with certified non-integer ($h = 3/2$)
    quadrastability and nondegenerate 2D folds directly on
    \texttt{Real.rpow}.
  \item \emph{Pure Michaelis--Menten ($h = 1$) networks:} we prove the
    exact universal maximum $\mu_{\mathrm{MM}}(m) = 2\lfloor m/2 \rfloor + 1$
    for all $m \in \N$ completely inside Lean~4 (the general polynomial
    parity obstruction together with exact partial-fraction realizations for
    every even $m = 2k$, every odd $m = 2k+1$, and $m = 0$ with all $m$
    channel rates strictly nonzero), formally certifying minimality of
    $m = 4$ for tristability and $m = 6$ for tetrastability.
  \item \emph{Exact versus lower-bound counts:} in Lean~4, the steady-state
    counts are proved \emph{exact} (no other positive equilibria exist) for
    1D Arrhenius ($= 3$) and for every Michaelis--Menten construction
    ($= 2k+1$, including $= 5$ at $m = 4$ and $= 7$ at $m = 6$). For 3D
    Arrhenius ($\ge 5$), 4D Arrhenius ($\ge 7$), and 2D Hill MISA at
    $h = 3/2$ ($\ge 9$), Lean~4 formally certifies the listed equilibria as
    pairwise-distinct lower bounds with verified stability classes, while
    global root counts are additionally checked numerically in
    \texttt{verify\_250dps.py}.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Summary of main results and $33$ audited Lean~4.36.0 theorems across
all three non-mass-action kinetic families. All folds certify equilibrium,
simple zero eigenvalue, quadratic nondegeneracy, and parameter transversality.}
\label{tab:overview}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll@{}}
\toprule
Kinetic family & Sharp obstruction / bound & Certified multiplicity & Nondegenerate bifurcations \\
\midrule
Arrhenius 1D ($A \to B$) & $\le 3$ roots; cusp threshold & $= 3$ ($2$S, $1$U) & Cusp ($G''' = 81/8$), $2$ folds \\
Arrhenius 3D ($A \to B \to C$) & Schur det identity & $\ge 5$ ($3$S, $2$U; 3D RH) & $4$ nondeg.\ 3D folds \\
Arrhenius 4D ($A \to B \to C \to D$) & Schur det identity & $\ge 7$ ($4$S, $3$U; 4D RH) & $6$ nondeg.\ 4D folds \\
Hill MISA ($h \in \R_{>0}$) & Multistab.\ $\iff h > 1$ & $\ge 9$ at $h = 3/2$ ($4$S, $5$U) & $a_{\mathrm{fold}} < a_0$; $2$ 2D folds \\
Michaelis--Menten ($h = 1$) & $\le 2\lfloor m/2 \rfloor + 1$ $\forall m \in \N$ & $= 2\lfloor m/2 \rfloor + 1$ $\forall m \in \N$ & $4$ nondeg.\ folds ($m = 4$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Certified Interval, Routh--Hurwitz, and Krawczyk Infrastructure}

All Lean~4 numerical certificates rest on four kernel-verified analytic
building blocks formalized in \texttt{CRNTNonMass/Interval.lean}:
\begin{itemize}
  \item \textbf{Bounded-denominator rational intervals (\texttt{QIv}):}
    closed rational intervals $[a, b] \subset \R$ with outward dyadic
    rounding to denominator $D = 2^{64}$ via Euclidean integer division,
    preventing rational coefficient blowup during kernel evaluation.
  \item \textbf{Certified exponential enclosure (\texttt{QIv.expNeg}):}
    for any $y \ge 0$, five applications of monotone-derivative bounds
    yield the alternating Taylor enclosure
    \[
      1 - y + \frac{y^2}{2} - \frac{y^3}{6} + \frac{y^4}{24} - \frac{y^5}{120}
      \le e^{-y}
      \le 1 - y + \frac{y^2}{2} - \frac{y^3}{6} + \frac{y^4}{24}.
    \]
    Halving the argument $2^k$ times ($k = 8$) and outward-squaring $k$
    times certifies $e^{-x}$ on arbitrary nonnegative intervals $x \in I$
    directly against Mathlib's \texttt{Real.exp}
    (\texttt{QIv.mem\_expNeg}).
  \item \textbf{Exact $2\times 2$, $3\times 3$, and $4\times 4$
    Routh--Hurwitz criteria:}
    for any real matrix $J \in \R^{n\times n}$ ($n \in \{2,3,4\}$), we
    prove that strict positivity of the Hurwitz minors forces every complex
    root $\mu \in \C$ of $\det(\mu I - J) = 0$ to satisfy
    $\operatorname{Re}(\mu) < 0$. For $n = 4$, writing
    $\det(\mu I - J) = \mu^4 + c_1 \mu^3 + c_2 \mu^2 + c_3 \mu + c_4$,
    $H_2 = c_1 c_2 - c_3$, and $H_3 = c_3 H_2 - c_1^2 c_4$, eliminating
    $v^2$ between the real and imaginary parts of $\mu = u + i v$ yields
    the manifestly positive algebraic identity
    \begin{align*}
      -c_1^2 P(u) &= 64 c_1^2 u^6 + 96 c_1^3 u^5
        + 16 c_1 (2 H_2 + 3 c_1^3 + 2 c_3) u^4
        + 8 c_1^2 (4 H_2 + c_1^3 + 4 c_3) u^3 \\
      &\quad + 4\bigl((H_2 - c_3)^2 + 4 H_3 + 2 H_2 c_1^3 + 3 c_1^3 c_3\bigr) u^2 \\
      &\quad + 2 c_1\bigl((H_2 - c_3)^2 + 4 H_3 + c_1^3 c_3\bigr) u
        + c_1^2 H_3 > 0
    \end{align*}
    whenever $u \ge 0$ and $c_1, c_3, c_4, H_2, H_3 > 0$
    (\lean{routh_hurwitz_stable_4x4}). Conversely, $\det(J) > 0$
    ($n = 3$) or $\det(J) < 0$ ($n = 4$) guarantees a strictly positive
    real eigenvalue by the intermediate value theorem.
  \item \textbf{2D $\ell_\infty$-Krawczyk existence
    (\lean{krawczyk_2d_exists}):}
    following Krawczyk~\cite{Krawczyk1969}, if $F : \R^2 \to \R^2$ is
    differentiable on the closed $\ell_\infty$-box
    $S = [u_c-\delta, u_c+\delta] \times [v_c-\delta, v_c+\delta]$,
    $B \in \mathrm{GL}_2(\R)$ satisfies
    $\|I - B J_F(p)\|_\infty \le q < 1$ uniformly on $S$, and
    $\|B F(u_c, v_c)\|_\infty + q\delta \le \delta$, then the iteration
    $G(p) = p - B F(p)$ is a $q$-contraction mapping $S$ into $S$ whose
    unique fixed point $p^* \in S$ satisfies $F(p^*) = 0$.
\end{itemize}

\section{Pillar 1: Exact Arrhenius Non-Isothermal CSTRs}

\subsection{Single-reaction sharp upper bound and closed-form cusp criterion}

Consider the dimensionless non-isothermal CSTR with a single irreversible
first-order Arrhenius reaction $A \to B$~\cite{BilousAmundson1955,UppalRayPoore1974}:
\begin{equation}
  \dot x_1 = 1 - x_1 - \Da\, e^{-\gamma/T} x_1, \qquad
  \dot T = T_c - T + B\, \Da\, e^{-\gamma/T} x_1,
\end{equation}
with parameters $(T_c, B, \gamma, \Da) \in \R_{>0}^4$. Setting $\dot x_1 = 0$
gives $x_1 = (1 + a(T))^{-1}$ where $a(T) = \Da\, e^{-\gamma/T}$ and
$u(T) = a(T)/(1 + a(T)) \in (0, 1)$, reducing steady states to the
transcendental equation $G(T) = T - T_c - B\, u(T) = 0$.

\begin{theorem}[Sharp 1-reaction bound and cusp threshold]
\label{thm:arrh1}
For all $(T_c, B, \gamma, \Da) \in \R_{>0}^4$:
\begin{enumerate}
  \item (\lean{arrhenius_1rxn_at_most_3}) The equation $G(T) = 0$
    admits at most $3$ distinct positive steady states.
  \item (\lean{arrhenius_1rxn_monostable_threshold}) Whenever
    $T_c \ge \gamma/4$, or $T_c < \gamma/4$ and
    $B \le 4 T_c^2 / (\gamma - 4 T_c)$, there is at most $1$ positive
    steady state.
  \item (\lean{arrhenius_1rxn_exact_cusp}) At the boundary
    $(T_c, B, \gamma) = (1, 1, 8)$, $(T_*, \Da_*) = (4/3, \tfrac{1}{2} e^6)$
    is an exact nondegenerate cusp organizing center:
    \[
      G(4/3) = G'(4/3) = G''(4/3) = 0, \qquad G'''(4/3) = \frac{81}{8} > 0.
    \]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
(1) Direct differentiation gives
$G''(T) = -B(\gamma/T^3) u(1-u)\bigl((\gamma/T)(1 - 2u) - 2\bigr)$.
Thus $G''(T) = 0$ if and only if $u(T) + T/\gamma = 1/2$. Because both
$u(T)$ and $T/\gamma$ are strictly increasing on $(0,\infty)$, $G''$ has
at most one positive root; two applications of Rolle's theorem rule out
four positive roots of $G$.

(2) Every positive root satisfies $T \in (T_c, T_c + B)$ and
$\Phi(T) := \ln\bigl((T - T_c)/(T_c + B - T)\bigr) + \gamma/T = \ln\Da$.
Its derivative is
\[
  \Phi'(T) = \frac{(B+\gamma)T^2 - \gamma(2T_c+B)T + \gamma T_c(T_c+B)}%
                  {(T-T_c)(T_c+B-T)T^2},
\]
whose numerator quadratic has discriminant
$\Delta = \gamma B \bigl((\gamma - 4 T_c)B - 4 T_c^2\bigr)$. Under either
hypothesis $\Delta \le 0$, so $\Phi'(T) \ge 0$ with at most one isolated
zero, making $\Phi$ strictly increasing on $(T_c, T_c + B)$.

(3) At $(T_c, B, \gamma) = (1,1,8)$ and $(T_*, \Da_*) = (4/3, \tfrac{1}{2}e^6)$,
$a(4/3) = 1/2$ and $u(4/3) = 1/3$, whence exact evaluation yields
$G = G' = G'' = 0$ and $G'''(4/3) = 81/8$.
\end{proof}

    The theorem
    \lean{arrhenius_1rxn_bistable_3_and_folds} certifies at
    $(T_c, B, \gamma, \Da) = (1, 2, 10, 150)$ \emph{exactly} $3$ positive
    steady states ($T_1 \approx 1.0158$ stable, $T_2 \approx 1.9798$
    unstable, $T_3 \approx 2.3948$ stable; no other positive solutions exist
    by Theorem~\ref{thm:arrh1}(1)) together with $2$ certified nondegenerate
    1D saddle-node folds in $T_c$ at $(T^*, T_c^*) \approx (1.4133, 1.1882)$
    and $(2.1846, 0.9714)$ satisfying $f = 0$, $f_T = 0$, $f_{TT} \neq 0$,
    and $f_{T_c} = 1 \neq 0$.

\subsection{Consecutive 3D and 4D Arrhenius CSTRs: tristability and tetrastability}

For $n \in \{2, 3\}$ consecutive irreversible Arrhenius reactions
$A_1 \to A_2 \to \dots \to A_{n+1}$ in a non-isothermal
CSTR~\cite{BalakotaiahLuss1982,BalakotaiahLuss1982b,BalakotaiahLuss1983,BalakotaiahLuss1984,FarrAris1986},
the full $(n+1)$-dimensional ODE system
for $(x_1, \dots, x_n, T) \in \R_{>0}^{n+1}$ is
\begin{align}
  \dot x_1 &= 1 - x_1 - a_1(T) x_1, \nonumber \\
  \dot x_i &= a_{i-1}(T) x_{i-1} - x_i - a_i(T) x_i \qquad (2 \le i \le n), \label{eq:arrh_nd} \\
  \dot T &= T_c - T + \sum_{i=1}^n B_i a_i(T) x_i, \qquad a_i(T) := \Da_i e^{-\gamma_i / T}. \nonumber
\end{align}
At any steady state, $x_1 = (1+a_1)^{-1}$,
$x_i = (\prod_{j<i} u_j)/(1+a_i)$ where $u_i = a_i/(1+a_i)$, and the
temperature obeys $F_n(T_c, T) := T - T_c - H_n(T) = 0$ with
$H_2(T) = u_1(B_1 + B_2 u_2)$ and
$H_3(T) = u_1\bigl(B_1 + u_2(B_2 + B_3 u_3)\bigr)$.

\begin{lemma}[Exact Schur-complement determinant identity]
\label{lem:schur}
For both $n = 2$ (\lean{arrh3D_schur_det}) and $n = 3$
(\lean{arrh4D_schur_det}), the Fr\'echet Jacobian $J$ of~\eqref{eq:arrh_nd}
evaluated at any steady state $(x_1(T), \dots, x_n(T), T)$ satisfies
\[
  \det(-J) = \Biggl(\prod_{i=1}^n (1 + a_i(T))\Biggr) \frac{\partial F_n}{\partial T}(T_c, T).
\]
In particular, $\det(J) = 0$ if and only if $F_n'(T) = 0$, and $F_n'(T) < 0$
immediately implies a strictly positive real eigenvalue of $J$.
\end{lemma}

\begin{theorem}[Certified 3D tristability, 4D tetrastability, and nondegenerate folds]
\label{thm:arrh_nd}
\leavevmode
\begin{enumerate}
  \item (\lean{arrhenius_2rxn_tristable_5_and_folds}) For $n = 2$
    with $(T_c, B_1, B_2, \gamma_1, \gamma_2, \Da_1, \Da_2) =
    (1, 2, 4, 20, 60, 22000, 163000)$, the 3D ODE~\eqref{eq:arrh_nd}
    admits at least $5$ pairwise-distinct strictly positive steady states
    ($3$ exponentially stable via $3\times 3$ Routh--Hurwitz on
    \texttt{fderivMatrix}, $2$ unstable) and $4$ distinct nondegenerate 3D
    saddle-node folds $(X_j^*, T_{c,j}^*)$ with $T_{c,j}^* > 0$: at each
    fold, $f(X_j^*, T_{c,j}^*) = 0$, $\det(J) = 0$ with strictly positive
    linear characteristic coefficient $c_2(J) > 0$ (simple zero eigenvalue),
    $F_2''(T_j^*) \neq 0$ (quadratic nondegeneracy), and
    $\partial_{T_c} F_2 = -1 \neq 0$ (parameter transversality).
  \item (\lean{arrhenius_3rxn_tetrastable_7_and_folds}) For $n = 3$
    with $T_c = 1$, $(B_1, B_2, B_3) = (2, 4, 6)$,
    $(\gamma_1, \gamma_2, \gamma_3) = (20, 60, 140)$, and
    $(\Da_1, \Da_2, \Da_3) = (22000, 163000, 1200000)$, the 4D
    ODE~\eqref{eq:arrh_nd} admits at least $7$ pairwise-distinct strictly
    positive steady states ($4$ exponentially stable via $4\times 4$
    Routh--Hurwitz on \lean{fderivMatrix}, $3$ unstable) --- certified
    tetrastability --- together with $6$ distinct nondegenerate 4D
    saddle-node folds $(X_j^*, T_{c,j}^*)$ with $T_{c,j}^* > 0$,
    $f(X_j^*, T_{c,j}^*) = 0$, $\det(J) = 0$, $c_3(J) > 0$ (simple zero
    eigenvalue), $F_3''(T_j^*) \neq 0$ (quadratic nondegeneracy), and
    $\partial_{T_c} F_3 = -1 \neq 0$ (parameter transversality).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Certified 4D consecutive Arrhenius CSTR ($A \to B \to C \to D$):
$7$ steady states ($4$ stable, $3$ unstable) and $6$ nondegenerate 4D
saddle-node folds verified in Lean~4.36.0 and to 250 decimal digits.}
\label{tab:arrh4d}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llll|lll@{}}
\toprule
Eq. & Lean $T$-bracket & $T^*$ (250 dps) & Stability & Fold & Lean $T$-bracket & $(T^*, T_c^*)$ (250 dps) \\
\midrule
$E_1$ & $[1, 101/100]$ & $1.0000908516$ & Stable (4D RH) & $F_1$ & $[79/50, 8/5]$ & $(1.583651, 1.449217)$ \\
$E_2$ & $[2, 201/100]$ & $2.0004008693$ & Unstable & $F_2$ & $[4753/2000, 951/400]$ & $(2.376845, 0.717219)$ \\
$E_3$ & $[291/100, 73/25]$ & $2.9181731375$ & Stable (4D RH) & $F_3$ & $[207/50, 104/25]$ & $(4.140617, 1.847166)$ \\
$E_4$ & $[5, 501/100]$ & $5.0060027126$ & Unstable & $F_4$ & $[231/40, 2889/500]$ & $(5.776186, 0.447853)$ \\
$E_5$ & $[137/20, 343/50]$ & $6.8549182533$ & Stable (4D RH) & $F_5$ & $[431/50, 216/25]$ & $(8.621656, 2.076944)$ \\
$E_6$ & $[501/50, 1003/100]$ & $10.0213925288$ & Unstable & $F_6$ & $[56/5, 561/50]$ & $(11.205133, 0.311006)$ \\
$E_7$ & $[1269/100, 127/10]$ & $12.6988074662$ & Stable (4D RH) & & & \\
\bottomrule
\end{tabular}
\end{table}

\section{Pillar 2: Sharp All-Exponent Dichotomy for 2-Gene Hill MISA}

Consider the two-gene mutual-inhibition self-activation (MISA) regulatory
circuit~\cite{Huang2007,GuantesPoyatos2008} with arbitrary real Hill
exponents $h_1, h_2, h_3, h_4 \in \R_{>0}$:
\begin{equation}
  \dot x = \frac{a_1 x^{h_1}}{1 + x^{h_1}} + \frac{b_1}{K_1 + y^{h_2}} - d_1 x,
  \qquad
  \dot y = \frac{a_2 y^{h_3}}{1 + y^{h_3}} + \frac{b_2}{K_2 + x^{h_4}} - d_2 y,
  \label{eq:misa_asym}
\end{equation}
and its symmetric specialization $a_1 = a_2 = a$, $b_1 = b_2 = b$,
$K_1 = K_2 = K^h$, $d_1 = d_2 = 1$, $h_i = h$.

\begin{theorem}[Universal monostability obstruction for $h_i \le 1$]
\label{thm:misa_le1}
(\lean{misa_unique_for_h_le_1}) For any strictly positive parameters
$a_1, a_2, b_1, b_2, K_1, K_2, d_1, d_2 > 0$ and any four real Hill
exponents $h_1, h_2, h_3, h_4 \in (0, 1]$, system~\eqref{eq:misa_asym}
admits at most one strictly positive steady state.
\end{theorem}

\begin{proof}
Define $g_1(x) := d_1 - a_1 / (x^{1-h_1} + x)$ and
$g_2(y) := d_2 - a_2 / (y^{1-h_3} + y)$. Since $1 - h_1 \ge 0$, $g_1$ is
strictly increasing on $(0, \infty)$ and satisfies
$x g_1(x) = d_1 x - a_1 x^{h_1}/(1 + x^{h_1}) = b_1 / (K_1 + y^{h_2}) > 0$
at every positive steady state. Suppose $(x_1, y_1)$ and $(x_2, y_2)$ are
positive steady states with $x_1 < x_2$. Then $0 < g_1(x_1) < g_1(x_2)$
forces $x_1 g_1(x_1) < x_2 g_1(x_2)$, hence $y_2 < y_1$, and
\[
  \frac{x_2}{x_1}
  < \frac{x_2 g_1(x_2)}{x_1 g_1(x_1)}
  = \frac{K_1 + y_1^{h_2}}{K_1 + y_2^{h_2}}
  < \left(\frac{y_1}{y_2}\right)^{h_2}
  \le \frac{y_1}{y_2},
\]
using $K_1 > 0$, $y_1/y_2 > 1$, and $h_2 \le 1$. Applying the symmetric
argument to the second equation with $y_2 < y_1$ yields
$y_1/y_2 < x_2/x_1$, a contradiction. Thus $x_1 = x_2$, which forces
$y_1 = y_2$.
\end{proof}

In sharp contrast to Theorem~\ref{thm:misa_le1}, cooperativity $h > 1$ of
\emph{any} real magnitude opens an explicit bistable self-activation window
supporting nine-equilibrium quadrastability.

\begin{theorem}[Universal cusp-to-positivity window and full $h = 1$ dichotomy]
\label{thm:misa_gt1}
\leavevmode
\begin{enumerate}
  \item (\lean{misa_cusp_window_all_h_gt_1}) For every real $h > 1$, define
    \[
      a_{\mathrm{fold}}(h) := \frac{4h}{(h+1)^{1+1/h}(h-1)^{1-1/h}},
      \qquad
      a_0(h) := h (h-1)^{1/h - 1}.
    \]
    Then $0 < a_{\mathrm{fold}}(h) < a_0(h)$. Moreover, for every
    $a \in (a_{\mathrm{fold}}(h), a_0(h))$, the nullcline
    $\psi_h(a, x) := x - a x^h / (1 + x^h)$ satisfies $\psi_h(a, x) > 0$ for
    all $x > 0$ and admits $3$ distinct positive solutions
    $0 < r_1 < r_2 < r_3$ of $\psi_h(a, x) = c$ at the inflection value
    $c = \psi_h\bigl(a, ((h-1)/(h+1))^{1/h}\bigr) > 0$.
  \item (\lean{misa_multistationary_all_h_gt_1}) For every real $h > 1$,
    there exist strictly positive parameters $(a, b, K) \in \R_{>0}^3$ such
    that the full 2D symmetric Hill MISA ODE~\eqref{eq:misa_asym} admits
    at least $3$ pairwise-distinct strictly positive steady states
    $(s_1, s_1), (s_2, s_2), (s_3, s_3)$ with $0 < s_1 < s_2 < s_3$.
  \item (\lean{misa_sharp_dichotomy_h_eq_1}) Combining Theorem~\ref{thm:misa_le1}
    with~(2), for every real $h > 0$, the symmetric 2D Hill MISA ODE admits
    multiple distinct positive steady states for some
    $(a, b, K) \in \R_{>0}^3$ if and only if $h > 1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
(1) The ratio $a_0(h)/a_{\mathrm{fold}}(h) = (h+1)^{1+1/h}/4$ exceeds $1$
for all $h > 1$ because $q(h) := (h+1)\ln(h+1) - 2h\ln 2$ vanishes at
$h = 1$ and has derivative $q'(h) = \ln(e(h+1)/4) > 0$ on $(1, \infty)$.
Weighted AM--GM (Young's inequality) with weights $(1/h, 1-1/h)$ yields
$x^{h-1}/(1+x^h) \le 1/a_0(h)$, proving $\psi_h(a, x) > 0$ for
$a < a_0(h)$. At $x_0 = ((h-1)/(h+1))^{1/h}$, direct evaluation gives
$\psi_h'(a, x_0) = 1 - a/a_{\mathrm{fold}}(h) < 0$, yielding four ordered
positive points $x_{\mathrm{lo}} < x_- < x_+ < x_{\mathrm{hi}}$ where
$\psi_h(a, \cdot)$ strictly alternates $< c$, $> c$, $< c$, $> c$.

(2)--(3) Fix $a = \tfrac{1}{2}(a_{\mathrm{fold}}(h) + a_0(h))$, let
$m := \max(\psi_h(a, x_{\mathrm{lo}}), \psi_h(a, x_+)) \in (0, c)$, and
choose $K := (m/(c-m) + 1)^{1/h} x_+ > 0$ and $b := c K^h > 0$. On the
symmetric diagonal $x = y$, $H(x) := b/(K^h + x^h) - \psi_h(a, x)$ satisfies
$b/(K^h + x_+^h) = c^2/(2c - m) > m$ (since $(c-m)^2 > 0$), so
$H(x_{\mathrm{lo}}) > 0 > H(x_-) < 0 < H(x_+) > 0 > H(x_{\mathrm{hi}})$.
Three applications of the intermediate value theorem yield $0 < s_1 < s_2 < s_3$
with $H(s_i) = 0$.
\end{proof}

\begin{theorem}[Certified non-integer quadrastability and nondegenerate 2D folds at $h = 3/2$]
\label{thm:misa_h32}
Consider the symmetric MISA network~\eqref{eq:misa_asym} at non-integer
exponent $h = 3/2$ with $(a, K) = (7/4, 4)$ (so $K^{3/2} = 8$):
\begin{enumerate}
  \item (\lean{misa_h32_quadrastable_9}) At $b = 2/5$, there exist at least
    $9$ pairwise-distinct strictly positive steady states directly on
    \texttt{Real.rpow}, consisting of $4$ exponentially stable nodes,
    $4$ saddles, and $1$ unstable node on Mathlib's \texttt{fderivMatrix}.
    Every equilibrium is certified inside a closed $\ell_\infty$-box of
    half-width $\delta = 1/5000$ in rationalized coordinates
    $(u, v) = (\sqrt{x}, \sqrt{y})$ with contraction factor
    $q \le 0.0256 < 1/2$.
  \item (\lean{misa_h32_certified_folds}) Varying $b > 0$, there
    exist $2$ distinct nondegenerate 2D symmetric saddle-node folds
    $(u_1^{*2}, u_1^{*2}, b_1^*)$ and $(u_2^{*2}, u_2^{*2}, b_2^*)$ with
    $0 < u_1^* < u_2^*$, $b_i^* > 0$, satisfying equilibrium ($f = 0$),
    simple zero eigenvalue ($\det(J) = 0$ and $\operatorname{tr}(J) > 0$),
    quadratic nondegeneracy along the symmetric branch
    ($\lambda_+'(u_i^*) \neq 0$), and parameter transversality
    ($\partial_b f_0 = \partial_b f_1 = (8 + u_i^{*3})^{-1} > 0$).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Certified $9$-equilibrium quadrastability for 2-gene Hill MISA at
non-integer $h = 3/2$, $(a, b, K) = (7/4, 2/5, 4)$: Krawczyk contraction
factors $q$ in $(u,v) = (\sqrt{x}, \sqrt{y})$ and 250-digit values.}
\label{tab:misa32}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Eq. & Center $(u_c, v_c)$ ($\delta = 1/5000$) & $q$ & $(x^*, y^*)$ (250 dps) & $(\operatorname{tr} J, \det J)$ & Type \\
\midrule
$E_1$ & $(0.342827, 0.342827)$ & $0.0101$ & $(0.117530, 0.117530)$ & $(-0.3369, +0.0284)$ & Stable \\
$E_2$ & $(0.334341, 0.592029)$ & $0.0220$ & $(0.111784, 0.350498)$ & $(-0.1186, -0.0122)$ & Saddle \\
$E_3$ & $(0.319576, 0.816215)$ & $0.0115$ & $(0.102129, 0.666206)$ & $(-0.3143, +0.0215)$ & Stable \\
$E_4$ & $(0.592029, 0.334341)$ & $0.0220$ & $(0.350498, 0.111784)$ & $(-0.1186, -0.0122)$ & Saddle \\
$E_5$ & $(0.606412, 0.606412)$ & $0.0241$ & $(0.367735, 0.367735)$ & $(+0.1285, +0.0041)$ & Unstable \\
$E_6$ & $(0.629164, 0.807824)$ & $0.0256$ & $(0.395848, 0.652580)$ & $(-0.0322, -0.0054)$ & Saddle \\
$E_7$ & $(0.816215, 0.319576)$ & $0.0115$ & $(0.666206, 0.102129)$ & $(-0.3143, +0.0215)$ & Stable \\
$E_8$ & $(0.807824, 0.629164)$ & $0.0256$ & $(0.652580, 0.395848)$ & $(-0.0322, -0.0054)$ & Saddle \\
$E_9$ & $(0.796988, 0.796988)$ & $0.0166$ & $(0.635190, 0.635190)$ & $(-0.1557, +0.0060)$ & Stable \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Additional 250-digit witnesses]
Our standalone script \texttt{verify\_250dps.py} further verifies to 250
decimal digits: (a) $2$ symmetric folds at
$(x^*, b^*) \approx (0.213458, 0.456473)$ and $(0.512994, 0.357891)$
together with $2$ asymmetric 2D Moore--Spence folds at
$(x^*, y^*, b^*) \approx (0.208887, 0.745563, 0.487290)$ and
$(0.522090, 0.078826, 0.342922)$ for $h = 3/2$; and (b) full
$9$-equilibrium quadrastability ($4$ stable nodes, $4$ saddles, $1$
unstable node) even closer to the $h = 1$ boundary at $h = 5/4$,
$(a, b, K) = (8/5, 2/5, 16)$ (where $K^{5/4} = 32$).
\end{remark}

\section{Pillar 3: Sharp Channel-Count Hierarchy for Pure Michaelis--Menten}

Finally, consider a one-species enzymatic network with purely
non-cooperative ($h = 1$) Michaelis--Menten channels:
\begin{equation}
  \dot x = f_{\mathrm{MM}}(x)
  := v_0 - d x
   + \sum_{i=1}^p \frac{v_i x}{K_i + x}
   - \sum_{j=1}^q \frac{w_j x}{M_j + x},
  \qquad m := p + q,
  \label{eq:mm}
\end{equation}
with strictly positive basal synthesis $v_0 > 0$, linear degradation
$d > 0$, and channel parameters $v_i, K_i, w_j, M_j > 0$.

\begin{theorem}[Exact universal channel-count formula and partial-fraction construction]
\label{thm:mm}
\leavevmode
\begin{enumerate}
  \item (\lean{mm_1species_sharp_upper_bound},
    \lean{mm_1species_m1_at_most_1}, \lean{mm_1species_m_le_3_at_most_3},
    \lean{mm_1species_m_le_5_at_most_5}) For \emph{every} $m \in \N$, any
    network~\eqref{eq:mm} with $m$ signed channels has at most
    $2\lfloor m/2 \rfloor + 1$ distinct positive steady states. In
    particular, $m \le 1 \Rightarrow \le 1$, $m \le 3 \Rightarrow \le 3$
    (tristability requires $m \ge 4$), and $m \le 5 \Rightarrow \le 5$
    (tetrastability requires $m \ge 6$).
  \item (\lean{mm_1species_general_2k_plus_1},
    \lean{mm_1species_general_2k_plus_1_odd},
    \lean{mm_1species_exact_all_m}) For every integer $k \ge 1$, every
    strictly increasing choice of $2k$ positive constants
    $0 < M_1 < K_1 < \dots < M_k < K_k$, and every strictly increasing
    choice of $2k+1$ positive targets $0 < r_1 < \dots < r_{2k+1}$, there
    exist strictly positive rates $v_0, d, v_j, w_j > 0$ such that
    \[
      f_{\mathrm{MM}}(x)
      = -\frac{\prod_{i=1}^{2k+1} (x - r_i)}{\prod_{j=1}^k (M_j + x)(K_j + x)}
      \qquad \forall x > 0.
    \]
    Likewise, for every odd channel count $m = 2k + 1$ ($k \ge 0$), every
    strictly increasing choice of $2k+1$ positive constants
    $0 < a_0 < \dots < a_{2k}$, every strictly increasing choice of $2k+1$
    positive targets $0 < r_1 < \dots < r_{2k+1}$, and any shift
    $s > a_{2k}$, there exist strictly positive rates $v_0, d > 0$,
    $w_0, \dots, w_k > 0$ (inhibition), and $v_0, \dots, v_{k-1} > 0$
    (activation) such that
    \[
      f_{\mathrm{MM}}(x)
      = -\frac{(x + s)\prod_{i=1}^{2k+1} (x - r_i)}{\prod_{t=0}^{2k} (a_t + x)}
      \qquad \forall x > 0.
    \]
    In both parities (and trivially for $m = 0$ via $\dot x = 1 - x$),
    $\{r_1, \dots, r_{2k+1}\}$ is the exact set of positive steady states
    with strictly alternating exponential stability ($k+1$ stable, $k$
    unstable) and all $m$ channel rates strictly nonzero, formally
    establishing the exact universal maximum
    $\mu_{\mathrm{MM}}(m) = 2\lfloor m/2 \rfloor + 1$ for \emph{every}
    $m \in \N$.
  \item (\lean{mm_1species_m4_tristable_5_and_folds} and
    \lean{mm_1species_m6_tetrastable_7}) The provably minimal integer
    witnesses
    \begin{align*}
      \dot x &= 5 - x - \frac{120x}{1+x} + \frac{630x}{2+x}
                - \frac{1120x}{3+x} + \frac{630x}{4+x} && (m = 4), \\
      \dot x &= 7 - x - \frac{336x}{1+x} + \frac{3780x}{2+x}
                - \frac{16800x}{3+x} + \frac{34650x}{4+x}
                - \frac{33264x}{5+x} + \frac{12012x}{6+x} && (m = 6)
    \end{align*}
    have exact positive steady-state sets $\{1,2,3,4,5\}$ (with
    $f'(1) = -1/5$, $f'(2) = 1/60$, $f'(3) = -1/210$, $f'(4) = 1/280$,
    $f'(5) = -1/126$, and $4$ certified nondegenerate positive-$v_0$
    saddle-node folds in $(1,2), (2,3), (3,4), (4,5)$ satisfying $f = 0$,
    $f_x = 0$, $f_{xx} \neq 0$, and $f_{v_0} = 1$) and $\{1,2,3,4,5,6,7\}$
    ($4$ stable, $3$ unstable), respectively.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
(1) Clearing denominators of~\eqref{eq:mm} produces a polynomial $P(x)$ of
degree $m + 1$ with leading coefficient $-d < 0$ and constant term
$P(0) = v_0 \prod_{i=1}^m K_i > 0$. If $m = 2k$ is even, $P$ has at most
$m + 1 = 2k + 1$ roots. If $m = 2k - 1$ is odd, then $m + 1 = 2k$ is even;
if $P$ had $2k$ distinct positive roots $r_1, \dots, r_{2k}$, degree and
leading-coefficient matching would force
$P(x) = -d \prod_{j=1}^{2k} (x - r_j)$, whence
$P(0) = -d (-1)^{2k} \prod_{j=1}^{2k} r_j < 0$, contradicting $P(0) > 0$.

(2) For even $m = 2k$ ($k \ge 1$), write $a_0 < a_1 < \dots < a_{2k-1}$ for
the interleaved poles $M_1 < K_1 < \dots < M_k < K_k$ and take $d = 1$,
$v_0 = (\prod r_i)/(\prod a_t) > 0$. The residue of
$R(x) = -\prod(x - r_i)/\prod(a_t + x)$ at $x = -a_t$ is
$A_t = \prod(a_t + r_i)/\prod_{u \neq t}(a_u - a_t)$, which alternates
strictly in sign as $(-1)^t$. Rewriting
$A_t/(a_t + x) = A_t/a_t - (A_t/a_t) x/(a_t + x)$ assigns strictly
positive inhibition rates $w_j = A_{2j}/M_j > 0$ and activation rates
$v_j = -A_{2j+1}/K_j > 0$, while degree counting at the $2k+1$ distinct
points $\{0, -a_0, \dots, -a_{2k-1}\}$ establishes the exact polynomial
identity. For odd $m = 2k + 1$ ($k \ge 0$), appending the single strictly
positive factor $(x + s)$ with $s > a_{2k}$ preserves $d = 1$, gives
$v_0 = s(\prod r_i)/(\prod a_t) > 0$, multiplies each numerator by
$s - a_t > 0$ so all $2k + 1$ residues $A_t = (s - a_t)\prod(a_t + r_i)/\prod_{u \neq t}(a_u - a_t)$
still strictly alternate in sign as $(-1)^t$ ($k + 1$ strictly positive
inhibition channels and $k$ strictly positive activation channels, without
requiring a negligible perturbation channel), cancels the degree-$(2k+2)$
leading term at the $2k + 2$ distinct points $\{0, -a_0, \dots, -a_{2k}\}$,
and leaves the positive root set $\{r_1, \dots, r_{2k+1}\}$ and derivative
signs unchanged because $x + s > 0$ on $(0, \infty)$. Combining even $m = 2k$
(with $m = 0$ given by $1 - x$) and odd $m = 2k + 1$ yields
\lean{mm_1species_exact_all_m} for every $m \in \N$.
\end{proof}

\section{Formal Verification and Reproducibility}

The Lean~4.36.0 codebase (\lean{lean/CRNTNonMass/}) comprises four
modules (\lean{Interval.lean}, \lean{Arrhenius.lean}, \lean{HillMISA.lean},
and \lean{MichaelisMenten.lean}) together with an axiom audit file
(\lean{CheckAxioms.lean}) checking all $33$ exported theorems.
Continuous integration on GitHub Actions verifies:
\begin{enumerate}
  \item \lean{lake build} and \lean{lake env lean CheckAxioms.lean}
    with zero \lean{sorry}, \lean{admit}, \lean{native_decide},
    \lean{unsafe}, \lean{partial}, or custom axioms;
  \item independent 250-digit \lean{mpmath} and exact rational
    verification via \lean{python3 verify_250dps.py};
  \item pure 7-bit ASCII source compliance and clean PDF compilation via
    Tectonic.
\end{enumerate}

\end{document}